\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,upquote,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[colorlinks,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Ein}{\operatorname{Ein}}
\title{The exponential integral at nonzero algebraic arguments}
\author{Christopher D. Long}
\date{4 January 2027}
\hypersetup{pdftitle={The exponential integral at nonzero algebraic arguments},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
Assuming the arithmetic interpolation comparisons of OpenAI and Gu, we prove
that for every nonzero algebraic $\alpha$, the exponential integral $E_1(\alpha)$
is transcendental over $\Q(2\pi i,e^{-\alpha})$. With the additional
input of Schanuel's conjecture for $-\alpha$ and $2\pi i$, this gives
the algebraic independence predicted by Fres\'an and Jossen in
Conjecture 12.6.5. We move the finite singularities of a convolution
system while keeping its exponential solution fixed. A logarithmic
frame accounts for the argument at infinity, and a scalar correction
allows the use of a common shift through the finite cuts.
\end{abstract}

\section{Statement and previous work}
Put $\beta=2\pi i$ and write $\gamma$ for Euler's constant.
For $\alpha\in\overline\Q^\times$ fix a path from $1$ to $\alpha$
in $\C^\times$, write $b_\alpha=\log\alpha$ on it and set
\[
 z_\alpha=e^{-\alpha},\qquad v_\alpha=E_1(\alpha)
   =\Ein(\alpha)-\gamma-b_\alpha,\quad
 \Ein(x)=\sum_{j\ge1}\frac{(-1)^{j-1}x^j}{j\,j!}.
\]
Changing branches adds an integral multiple of $\beta$ to $v_\alpha$.
The goal of \cite[Conjecture 12.6.5]{FJ} is algebraic independence
over $\Q$ of $\beta,z_\alpha,v_\alpha$ at each such argument separately.

\begin{theorem}\label{move}
Assume the arithmetic interpolation results of \cite{I,II} and
the comparison inputs of \cite{Gu} specified in Section~\ref{rules}.
For each $\alpha\in\overline\Q^\times$ on any branch,
$v_\alpha$ is transcendental over $\Q(\beta,z_\alpha)$.
If $\beta,z_\alpha$ are algebraically independent over $\Q$,
then so are $\beta,z_\alpha,v_\alpha$.
\end{theorem}
The second hypothesis follows from the Schanuel assertion
in \cite{Sch} for the two arguments $-\alpha,\beta$. They are
linearly independent over $\Q$ by the transcendence of $\pi$,
and their exponentials are $z_\alpha,1$. We take these recent
preprints as inputs. All conclusions are pointwise in $\alpha$.

On the positive axis $E_1(\alpha)=\int_1^\infty
e^{-\alpha t}\,dt/t$. Rivoal \cite[Theorem 2(ii) and Section 5]{Riv}
obtains a lower bound of two for the transcendence degree
of $\gamma+\log\alpha,e^\alpha,e^\alpha E_1(\alpha)$ off
the nonpositive real axis. Krisman \cite{Kris} gives independence
of $\pi,e^\alpha,\Ein(\alpha)$ off the real and imaginary axes.
Passing from the entire function to $E_1$ requires subtracting
$\gamma+\log\alpha$, which need not belong to the coefficient field.
The compact polynomial integrals in \cite{EIT} have different
endpoints and integrands.

Gu \cite{Gu} introduced the shifted convolution columns and
the comparison across their real cuts for Euler's and Gompertz's
constants. The interpolation of all coefficients in \cite{Triple}
gave a three-variable extension at one. The case $\alpha=1$
of the present conjecture is already a consequence of
\cite[Corollary 9]{Ord}, which allows ordinary periods as
coefficients for the pair. Here we use the scalar correction
of \cite[Section 10]{Ord} and give its proof in this setting.
We need neither the ordinary-motive frame theorem nor the
two-stage stopping argument of that paper. The dilation was
considered for positive integer cuts in \cite[Section 6]{One}.
For a complex argument the direction of the finite cuts moves
but the direction of exponential decay stays fixed.

\section{Columns and determinations}
Use a fixed finite Galois field $K_0$ containing $i,\alpha$,
with a distinguished embedding. Take a finite set of positive
integer translations $l$, and integers $0\le d\le N$. In a block $l$ let
$D=\partial_V$ on monomials through degree $d$,
$J e_j=\alpha(l+j)e_j$ in the basis $e_j=V^j$. Use
\[
 (x-J)Y'=DY,\qquad v_0'=v_0+\pi_0Y,
\]
with $\pi_0$ summing constant coordinates across blocks and one
last row for all blocks. Write $K^{\rm cut}_0(s)=1$ for the constant kernel and, for $r>0$ and $s>r$, put
\[
 K^{\rm cut}_r(s)=\int_{t_i\ge1,\ \sum t_i\le s}\prod_{i=1}^r dt_i/t_i .
\]
Scaling the integration variables and differentiating the lower
faces gives $s (K^{\rm cut}_r)'(s)=rK^{\rm cut}_{r-1}(s-1)$. Start column $j$ at
$\alpha(l+j)$ with regular part
\[
 Y_h=\binom{j}{h}K^{\rm cut}_{j-h}(x/\alpha-l-h)\quad(0\le h\le j)
\]
and zero for $h>j$. The last component is
$e^x\int_{\alpha(l+j)}^x e^{-w}Y_0(w)\,dw$.
These expressions solve the displayed system. Multiply each
column by $\beta^{N-j}$. Initially take $\alpha>0$ and $x$
beyond the starts. For the unscaled column the coefficient
of $e^x$ in the difference from the tail
$-\int_0^\infty e^{-t}Y_0(x+t)\,dt$ is
\[
 \int_{\alpha(l+j)}^\infty e^{-w}K^{\rm cut}_j(w/\alpha-l)\,dw
    =e^{-\alpha l}E_1(\alpha)^j .
\]
Indeed integrate $w$ first from $\alpha(l+\sum t_i)$, also
for the empty product.

Continue in $\alpha$ with large positive $x$ beyond twice
the maximum modulus of all starts along the fixed path.
The compact integrals continue by deforming the paths, or
by using $w/\alpha$ and the fixed integer poles. The tail
is holomorphic along this deformation by regular singular
growth at infinity, locally uniform on compact parameter
neighborhoods. This proves the coefficient identity on the
chosen branch even at negative arguments, without integrating
a growing exponential out a rotated ray.

For the two boundary values across the ray of starts use the
regular gap formula \cite[(2.11)]{Gu} after dilation. Here is
why the last row adds no new monodromy term. At a start
$\alpha(l+h)$ the residue has image in the corresponding
$h$-rows with zero last coordinate and square zero. The gauge
with constant term identity exists since $n-\operatorname{ad}R$
is invertible for $n>0$ and nilpotent residue $R$.
The compact columns starting there are holomorphic with these
coordinate initial values up to their nonzero scalings.
In fact, putting $t_i=1+\epsilon s_i$
at argument $r+\epsilon$ gives a factor $\epsilon^r$ and a
holomorphic integral on a fixed simplex. Earlier rows vanish by the shrinking simplex and the integral
in the last row starts at zero. Thus local monodromy minus
identity has image in those columns, also for coincident
starts. Its coefficients are determined by the regular rows.
To see the exact matrix, compare upper and lower continuations
in $x/\alpha$ from the right. Crossing a start from right to
left changes only rows starting there in the comparison
matrix, by the local variation just proved. Include the free
exponential as last column. Its row stays the last row of the
identity. Each regular row changes at most once and so has
either its initial value or its value after the full circuit.
Thus on a gap $(a,a+1)$ the change from upper to lower labels is
\[
 C_a=I+P_{>a}(\mathsf T-I),
\]
where $P_{>a}$ selects $l+j>a$ and $\mathsf T$ is the
positive full turn. The regular part is precisely Gu's
one-kernel restriction after dilation. A full turn translates $w=V/B$ in normalized
labels by one. Here $B$ is the formal weight label evaluated at
$\beta$. In particular $w^j$ denotes the column scaled by
$\beta^{N-j}$, with no further division. Consequently a label $P(w,Z)$ has exponential
coefficient on turn $k$ equal to
\[
              \beta^N P(k+v_\alpha/\beta,z_\alpha).
\]
The variable $Z$ denotes block translation. The sectorial seam
for the exponential stays at the negative real axis. It need
not coincide with the ray used to describe the compact basis.

More explicitly, the lift of $Z^l w^j$ is the scaled compact
column in block $l$ with its last component in the common row.
For a label $F$ let $a_k(F)$ denote the displayed coefficient,
let $Y_F(q)$ include the last component, and set
\[
 Y_F^{\rm s}(q)=Y_F(q)-a_k(F)(0,e^x),\quad q=\log x,\quad
 |\Im q-2\pi k|\le\pi+1/10 .
\]
Choose the nearest sector with a fixed tie convention when
evaluating. For a chart continue its departure formula on
the overlap. The exterior determination uses
$\log(x/\alpha)=q-b_\alpha$ and is reached from the rotated
right ray along an exterior arc. Thus its difference from a
rotated half-plane determination outside all the poles is a
whole number of turns. With $q$ shifted by $k\beta$ the
corresponding sector index shifts by $k$ and the relabelling is
$\mathsf T^k$. These statements follow from the full circuit
and $a_{j+k}(F)=a_j(\mathsf T^k F)$.

\section{Comparison inputs and the winding identity}\label{rules}
Use II for \cite{II}. We use the internal setting and the
sampling convention of \cite[Section 3]{Gu}. For II's infinite
parameter $\mathsf X$ take
\[
 \Lambda=\log\mathsf X,\quad t_a=\exp(\Lambda^a),\quad
 L=\lceil t_{0.5}\rceil,\quad T=\lceil t_{1.1}\rceil,\quad W=\log T .
\]
Negligible means $O(L^{-c})$ for every fixed $c>0$ in the
normalized units. A wide entry has positive logarithm bounded
above by a polynomial in $\mathsf X$. All polynomial exponents
in internal size estimates are standard. We recall the inputs
to make the dependence on the comparison theory explicit.

\begin{itemize}
\item Use II, Sections 4--6, with $m_{\rm jet}=\lceil t_{0.86}\rceil$,
prime $p_f\sim L^3$, $b=m_{\rm jet}\Lambda^3/p_f$ and
$b_0=[K_0(\zeta_{l_0}):\Q]b$ with $l_0\sim\Lambda^{100}$
as there. The fibre at width $h$ in value coordinates consists
of copies of $B_h$. The generating object $Q_h$ has length at
most $h b_0$ and $B_h$ has length $hG_{\rm mass}$ with
$G_{\rm mass}/b\asymp p_f/\Lambda^3$. At fractions $s_j\ge0$
the request is $\sum_j Y_j\tau^{hs_j}Q_h$ for columns $Y_j$.
The shifts decrease the objects by inclusion and fraction one
gives zero. A rational expansion in columns of no larger
fraction gives an inclusion in their request at logarithmic
height $o(t_{0.83})$ by II after Proposition 6.9.
\item Deficit against $X$ is the length of $(S+X)/X$ for
the requested object $S$, divided by $Tb$. Images contract
costs and the cost against $f^{-1}X$ equals that of $fS$
against $X$. Use II, Proposition 6.3 on the whole carried
domain. Length units are $Tb$ and energy units $T^2b$.
Take the worst component mean over choices of one site
per component, independent of the pad index. Sampling permits
arbitrary conditional distributions of sites over each
component, retaining all source weights in arithmetic transfer.
An inequality in mean controls the mean positive excess.
\item We use the free graphs, prediction, energy, one-use and
sampling rules summarized in \cite[Section 3.2]{Gu}, including
the identification of $x$ and $1/x$ presentations with zero
punctured. This last extension of II's affine-center rule uses
the bounded stopped holomorphic function $1/x$ on the outer
region. The punctures below have polynomial count in $L$,
log sizes and log inverse separations $O_\alpha(1+\log R)$.
All rational denominators on the runs and their inverses are
wide there, by factoring over the punctures. At a safe stopped
step in the inner half of a chart, II, Proposition 7.13
bounds the starting cost by the mean terminal cost for
horizontal holomorphic columns wide on the full chart when
each initial fraction dominates the corresponding terminal
mean.
\item We use the exponential obstruction of
\cite[Proposition 3.1]{Gu} from II, Section 11, with the fixed
field convention explained below. The last sites have the
form $(\zeta_{p_f}-1)t_i$ on the complex components,
$|t_i|=e^{-A_f}$ with $A_f=L(\log L)^{1/20}$.
The mesh depth $r_{\rm mesh}$ is
$(p_f^{\,f}-1)\lambda_{k_*} A_f$ for
$f=\operatorname{ord}_{l_1}(p_f)>p_f$ as in II, Section 11.2.
At width $h/T=L^{-o(1)}$ the request on $e^x$ cannot have
negligible deficit with sampling and energy and worst mean
length at most $L^2$.
\end{itemize}

For clarity we write $r_{\rm mesh}$ for Gu's mesh depth, $r$
for the fixed degree of the relation, $m$ for the number of
interpolation factors and $m_{\rm jet}=\lceil t_{0.86}\rceil$
for II's jet order. Keep all scales of Gu, in particular
\[
 A=W(\log W)^{1/20},\quad \rho=(\log W)^{-1/100},
 \quad \lambda_i=2^{-i},\quad k_*=\lceil20\log_2 L\rceil .
\]
Put $J_0=\lceil W^2(\log W)^{3/5}\rceil$.
Use $\theta_i=(k_*-i)(2J_0+10)$,
$D_c=\lceil W^4\rceil$, $R=\lceil W^{100}\rceil$,
$N=2\lceil W^{20}\rceil$, $d=(\theta+1)D_c$,
$l_\pm=2R\pm(R+\theta D_c)$. The full lists are
\[
          Z^l w^j\beta^p,\qquad l_-\le l\le l_+,\quad 0\le j,p\le d .
\]
At pack $i<k_*$ use their sectorial columns at range $\theta_i$.
Use weight $N$ once in each label. The powers indexed by $p$
are actual scalar copies. The final request is the compact
column for $Z^{2R}$. Use the deficit, length and energy units
of Gu, Section 3, with negligible errors at W precision.

\paragraph{A scalar identity.}
Assume for contradiction that $t=-v_\alpha/\beta$ is
algebraic over $\Q(\beta,z_\alpha)$. Over $K=\Q(\beta)$
take $P(X,Z)=\sum_{j=0}^r p_j(Z)X^j$ of degree $r>0$ in
$X$ with $P(t,z_\alpha)=0$ and with coefficients generating
the unit ideal in $K[Z]$. If $z_\alpha$ is transcendental over
$K$, take the primitive part of a cleared minimal polynomial.
If it is algebraic, $t$ is algebraic over $K$ and we may omit
$Z$. Clear scalar denominators in $P$ and a B\'ezout identity
to obtain
\[
 P\in\Q[\beta,Z][X],\qquad
 \sum q_j(Z)p_j(Z)=b_{\rm rel}\in\Q[\beta]\setminus\{0\},
 \qquad q_j\in\Q[\beta,Z].
\]
Take $\mathcal I=[-J_0-10,J_0+10]\cap\Z$,
$m=|\mathcal I|-r$, $R_k=P(k-w,Z)$. For any $r+1$ distinct
turns $J$, interpolate at $k-w$ and apply $\sum_j q_j[X^j]$.
This gives
\[
 b_{\rm rel}=\sum_{k\in J} R_k
 \sum_j q_j(Z)[X^j]\prod_{l\in J\setminus\{k\}}
                       \frac{X+w-l}{k-l}.
\]
Apply this identity $m$ times using the first $r+1$ unused
turns and discarding only the selected turn at each step.
Grouping by the final unused set gives
\begin{equation}\label{group}
 b_{\rm rel}^m=\sum_{|E|=r} H_E(w,Z)
                \prod_{k\in\mathcal I\setminus E} R_k .
\end{equation}
Each term evaluates to zero outside $E$ in $\mathcal I$
because $k-w=t$ on turn $k$. Here evaluation uses the
substitution before the single common weight $\beta^N$.
The degrees in $w,Z,\beta$ increase by $O_P(m)$ including
all factors. There are at most $(r+1)^m$ branches with a
common denominator dividing $(c_0(|\mathcal I|!)^r)^m$
for a fixed $c_0$. The coefficient norm grows at most
polynomially in $|\mathcal I|$ per step, giving polynomial
bit bounds in $W$ after grouping. There are polynomially
many groups since $r$ is fixed. As $m=o(D_c)$, one range
increase absorbs each expansion, with $d=O(W^7)<N$.
Coordinate inclusions preserve both lifts at fixed weight.

\section{The source at infinity and arithmetic estimates}
Let $\mathcal B e_j=\beta^{N-j}e_j$ and
$H(s)=e^{-\gamma s}/\Gamma(1+s)$. With
$D^{\underline n}=\prod_{a=0}^{n-1}(D-a)$ put
\[
 \Phi(s)=e^{-sJ}\exp(D\Ein(\alpha s)),\quad
 G_n=[s^n]\Phi(s)\,D^{\underline n},\qquad G(t)=\sum G_nt^n.
\]
Dilation of the regular part of Gu's formula multiplies $G_n$
by $\alpha^n$ relative to argument one. Indeed put $y=x/\alpha$. The regular equation becomes
$(y-J/\alpha)Y_y=DY$ with the same initial columns in the
$y$ variable. The factor $y^D$ becomes $x^D e^{-b_\alpha D}$
with the determination of Section 2. Substitution into
\cite[Section 2]{Gu}, with only the cut kernel retained,
now gives the regular matrix
\[
       G(1/x)x^D H(D)e^{-b_\alpha D}\mathcal B.
\]
On each exterior sector form the map $Y^s$ by taking the matrix
of sectorial columns and multiplying on the right by the
inverse of $x^D H(D)e^{-b_\alpha D}\mathcal B$. It is horizontal
from the Kummer source and has formal coefficients
$\binom{G_n}{-\pi_0 S_n}$, where
\[
 G_n(D-n)-DG_n=JG_{n-1}(D-n+1),\qquad
 S_n=S_{n-1}(D-n+1)+G_n,\quad S_0=G_0=I .
\]
The first recurrence follows from $[J,D]=-\alpha D$, the
second from the inhomogeneous last equation. In particular
$S_n$ does \emph{not} scale by $\alpha^n$.

\paragraph{Calibration of the extra logarithm.}
Identify $V^j/j!$ with $s^{d-j}$ modulo $s^{d+1}$.
Thus $D$ acts as multiplication by $s$. Factorial basis changes
are rational of polynomial bit size. For \emph{each} $p=0,\dots,d$
use the tail starting at $N+p-d$ as in \cite[Lemma 4.2]{Gu}.
II,
Theorem 9.4 at order $N+p$ gives $H(s)\beta^{N+p-d}(\beta s)^j$ for $0\le j\le d$.
Take the preimage by multiplication by $s^{N+p-d}$, using triangular
invertibility on the quotient and matching lengths. With this
whole matrix as auxiliary constant apply II, Theorem 8.6 and
Corollary 8.8 to
\[
 w_0(t)=\alpha^{-1}+(1-\alpha^{-1})t,\qquad
 w_0(t)^s(\beta s)^k,\quad 0\le k\le d .
\]
For $\alpha=1$ omit this step on the zero-log branch,
using the rational change below for other branches. Otherwise the extra puncture
is distinct from zero and one. At one the first column is an
ordinary seed with value $1$. More precisely, use two
independent truncated variables before multiplication, the
logarithmic connection on the first factor and the trivial
connection on the second. The seed map is the first column
tensored with the identity, applied to the whole calibrated
tail. Its Taylor series at $1$ meets the ordinary point test
since $w_0(1)=1$ and the residue after multiplying the
connection by $t-1$ vanishes there. Turns $0,\ldots,d$ in one block
span by the Vandermonde matrix $(n^j/j!)$, with polynomial rational
inverse bounds by interpolation and $d=o(R_P)$ for II's
pin budget. The finite
exponential series bounds the frame and inverse, the monodromy
and inverse have the rational factorial coefficients of II,
Lemma 9.1, and the pullback denominator is fixed. Choose
$\log w_0(0)=-b_\alpha$. Any additional fixed winding is a
rational basis change.

Multiply the two output polynomials modulo $s^{d+1}$. This
rational map gives exactly the columns
$H(s)e^{-b_\alpha s}\beta^{N+p-d}(\beta s)^{j+k}$ when
$j+k\le d$ and zero otherwise. Duplicates are identical and
the surviving distinct columns form an invertible frame,
so lengths match by II, Lemma 8.7. This avoids an assumption
of arbitrary tensor closure or calibration of $\log\alpha$
alone. Reversing the index $j+k=d-h$ gives the desired
$\beta^p H(D)e^{-b_\alpha D}\mathcal B$ after the factorial
basis change. Use II, Corollary 8.9 at
$x^{-L}$ with residue $-D/L$, whose turn translates the
normalized label by $-1/L$. Changing the determination of
$\log(x^{-L})$ from $-Lq$ therefore costs only a rational
translation, with polynomial bit size for the turns used here. No Euler calibration under an
algebraicity assumption on $\gamma$ is used.

\paragraph{Estimates to be transported.}
For $M$ a polynomial in $W$ bounding dimensions, weights
and all conjugate starts, the nilpotent sum gives
$\|\Phi(s)\|\le\exp(\operatorname{poly}(M)+C_\alpha M|s|)$.
Cauchy's estimate at radius $n/(C_\alpha M)$ and
$\|D^{\underline n}\|\le n!\exp(\operatorname{poly}(M))(1+n)^d$
give geometric coefficient bounds for $G$ after enlarging $M$.
For $|\arg x|\le2\pi/3$ the positive tail has
$|x+t|\ge (|x|+t)/2$. On disks of a small fixed fraction
of this radius Cauchy's derivative estimate costs at most
$j!(C/|x+t|)^j$ times the local bound for the regular columns.
For $x$ in this sector the last component of the
sectorial column is the negative of the positive-direction
Laplace integral of the constant coordinate. This follows
from the coefficient identity on the positive ray and
continuation through points with uniformly large $|x+t|$.
Integrate by parts $n$ times. Near the negative axis instead
integrate from $x/2$ to $x$, where the endpoint contribution
is damped by $e^{\Re x/2}$. A polynomial growth bound at the
initial endpoint follows by continuing from a fixed large
circle along the ray using the last equation. The same
argument applies to either determination. In this case
the initial circle can have radius $10(1+|\alpha|)R$.
On it the compact columns have log norm polynomial in $W$
by the simplex integral on the rotated right ray and
continuation on the circle. The subtraction has the same
bound there. On the radial segment $\Re x\le-|x|/2$
the variation-of-constants kernel decays in the forward
direction, and the regular factor has only powers of
$\log x$ besides its convergent series. These bounds persist
on slightly smaller fixed relative disks, using the overlap
of the two estimates (the positive-direction bound holds
with a larger constant slightly beyond $2\pi/3$). Truncating the
geometric regular series before each derivative at order
$n-j$ gives the remainder bound below. Indeed, differentiating
$x^{D-a}$ successively introduces $(D-a)^{\underline j}$,
so the coefficient of order $m$ in the sum of the differentiated
regular matrices is $\sum_{a=0}^m G_a(D-a)^{\underline{m-a}}=S_m$.
On either integration segment the endpoint or integrated
remainder, after removing the source, is bounded in norm by
\[
 \exp(\operatorname{poly}(M+|\log x|))
 \left[(C_\alpha Mn/|x|)^n+e^{-|x|/C_\alpha}\right]
\]
for $1\le n\le |x|/(C_\alpha M)$. The derivative factors are
absorbed by increasing $C_\alpha M$ and summing $n$ terms.
The exponential error on the seam is controlled by decay,
independently of the direction of $\alpha$.

For the arithmetic blocks of \cite[Lemma 4.3]{Gu} take an
integer $Q_0>0$ with $Q_0\alpha$ integral. Through order
$n=\lceil 10^5 h/(\lambda A)\rceil$ the clearing scalar
$c=Q_0^n(n!)^2$ works for both sequences. For $G$ this follows
from dilation and the factorial clearing at one, and for $S$
from the second recurrence. All conjugates after clearing
have $O_\alpha(n\log(2n))$ bits by the same series bounds.
For an interval of length at most $\lceil T^{0.6}\rceil$
the first recurrence inverts $j+\operatorname{ad}D$ by a finite
sum through power $2d$. Clear each transition by
$Q_0 j^{2d+1}$. The resulting common interval denominator
$q_I$ and the cleared partial transition products $q_I P_j$
have $T^{0.6+o(1)}$ bits. Use a fixed integral basis.
For the cleared initial vector $a=q_I b+r$ divide its
integer coordinates with remainders of size less than $q_I$.
Then
\[
 P_j a=(q_I P_j)b+P_j r.
\]
The second term is integral by subtraction and short by the
transition bounds. This separates long common entries from
short varying entries as required by II, Proposition 6.16.
For the order of the factors in that rule, put the coordinates
of $b$ and a unit in the common row and put the entries of
$q_I P_j$ and the correction in the short column for each output
entry. There are $T^{0.4+o(1)}$ intervals and the block size
is below $T^{0.61}$. The twist $cS^\nu$ with $\nu=\lceil C n\log(2n)\rceil$
uses Gu's scalar variable $S$ and sufficiently large fixed $C$.
Here $\log n=W+O(\log L)=o(A)$, so the scalar depth
$O(\lambda n\log(2n))$ is $o(\rho h)$.
The fixed Galois field must be used throughout the tour with
$\kappa=[K_0:\Q]/2$ in the depths of the other embeddings.

\section{Arithmetic and complex passages}
Use the graph, sampling and persistence rules of
\cite[Sections 3--4, 6--7]{Gu} recalled in Section~\ref{rules}.
Fix $0\le i<k_*$ and width $h\le T$ with $T/h$ polynomially
bounded in $L$. Each passage reduces width to $(1-\rho)h$.
Bounds are uniform over these settings for fixed argument,
determination and hypothetical relation. By preservation below
we mean the same upper bounds up to negligible additive errors
on common buffers, as in Gu, Propositions 4.4 and 6.1.
The degree bound $d$ in a given list is always taken at
its own range.

\begin{lemma}[Arithmetic passage]
From the outgoing circle in pack $i$ at $\log|x|=A$
to the arriving circle in pack $i+1$ at $\log|x|=A'$ below,
one can preserve energy, worst mean length and the upper
bound on deficit with sampling for the sectorial list at
$\theta_i$.
\end{lemma}
\begin{proof}
Write $\lambda=\lambda_i$, $\kappa=[K_0:\Q]/2$.
II, Sections 4.2 and 8.5, restrict both complex tuples to the
chosen embedding. In particular every occurrence of $\alpha$
there has the same value. The other places contribute to the
price of a variable of setting $(a,b')$ through the root
increment $\kappa\lambda b'$. The depth at target increases
further by $\lambda b'/2$. Use setting $(A,4/L)$ for the common
factor of the $1/x$ circle and $(4,4)$ for $S$. Hence
\[
 A'=2A+(8\kappa+4)/L,\qquad
 n_i=L\lceil r_{\rm mesh}/(L\lambda)\rceil+1.
\]
Use sites $1/x=u\xi^j$ for $0\le j<n_i$, where $u$ is
the common factor and $\xi$ the chosen primitive $n_i$th
root on the component. The powered circle has setting $(LA,4)$ and primitive angular
root since $(n_i,L)=1$. In Gu's Lemma 4.1 the polynomial
substitution of the $L$th power preserves all three depths and
the disk inclusions with this $\kappa$. The energy test on the
inverse circle still uses the integral ratios
$n_i g_0/(\xi^{-j}-\xi^{-k})$, where $\xi$ is primitive and
$g_0$ has setting $(r_{\rm mesh}/\lambda,10\log(2n_i))$.
The extra depth is $O_\kappa(\lambda\log(2n_i))$, polynomial
in $L$ and negligible compared with $r_{\rm mesh}$. Use II's
separate pin count $\lceil r_{\rm mesh}/(10^5\kappa\lambda)\rceil$
at calibration, not $n_i$. The final finite tour uses II,
Section 11.2 with the same fixed field. The degree factor
$b_0/b=O_{K_0}(\Lambda^{100})$ in Gu's Proposition 3.1
retains its order.

The block calculation of Section 4 uses the integral basis of
$K_0$ inside the product basis of II, Section 4.2. Coordinates
outside that slice are zero. Fixed algebraic connection entries
are carried by the common label rule after clearing a fixed
integer and using its inverse rational action. At the marked
sites the inverse pole factors are wide units since
$|1-\alpha(l+j)/x|\ge1/2$. Nilpotence gives the regular
frame bounds on the powered circle and the translation by
$-1/L$ gives rational monodromy and inverse of polynomial
bit size. Take direct sums of the sources calibrated in
Section 4 over $p,l$, then sum the copies at each $l$ by
a rational horizontal map $P_0$ before the sectorial map.
Only the full domain request $\mathcal R$ needs matching lengths.

Let $Y_{<n}$ denote the truncation of the sectorial map $Y^s$
at orders below $n$. Apply II, Proposition 6.16, to $cS^\nu$
and $cS^\nu Y_{<n}$ with the offsets and dimensions of
Section 4. Choose $C$ there so that $\log_2 c\le\nu/2$
and $\nu$ dominates twice the sum of both bit bounds.
The twist coefficients on both tuples satisfy
\[
 |c\binom{\nu}{j}S^{\nu-j}|
 \le 2^{3\nu/2}e^{-4(\nu-m_{\rm jet})}\le1
 \quad(0\le j\le m_{\rm jet}).
\]
Here $m_{\rm jet}=o(n)$ and $\log(Mn)=o(A)$.
Take a relative disk at each marked point using its chosen
sector, even for a point on the seam. Use that formula on
the entire disk, shrinking the fixed relative radius to
stay in the overlap allowance. There
$\log|x|\ge A-O(1)$ and the logarithmic prefactor is
$\operatorname{poly}(W)=o(An)$. The two errors there are
therefore at most $\exp(-(1-o(1))An)$ in sum, since
$e^A/(An)\to\infty$. Cauchy extraction in $1/x$ costs
$O(m_{\rm jet}(1+A'))=o(An)$ in the logarithm. This is
polynomial in II's ambient parameter, giving wide exact jets.
All mixed error coefficients through the required order
have depth at least $\lambda An/4\ge25000h$.
Thus II, Theorem 5.5 removes the remainder on distributions.
Use Proposition 6.17 on the exact horizontal maps, adding
$\nu\,dS/S$ to the target connection. We have
\[
 v_{\rm t}(cS^\nu)=(6+4\kappa)\lambda\nu
       -(\lambda/2)\log c=O_\alpha(hW/A)=o(\rho h).
\]
Consequently the width reduction kills the scalar kernel by
II, Theorem 5.5.

For source data $X$ transfer $cS^\nu X$ to $X_{\rm tr}$,
take the preimage by $cS^\nu$ and reduce width. On each
physical circle the scalar is constant, so these are the
free graph operations of Gu, Proposition 4.4. The reduced
preimage embeds as a quotient of a subobject of $X_{\rm tr}$,
giving the length bound. The inverse-circle energy test and
one use of each moving datum give the energy bound. The
reduced target deficit is bounded by the cost of
$cS^\nu Y^s P_0\mathcal R$ against $X_{\rm tr}$ by the
preimage identity and contraction. II, Proposition 6.3
bounds this by the conditional mean of the corresponding
source cost against $cS^\nu X$, which contracts from the
original source deficit. This works under each target
sampling with full source weights. No inverse of a projected
period matrix occurs.
\end{proof}

\begin{lemma}[Complex passage]
Under the dependence in Section~\ref{rules}, within pack
$i+1$ one can pass from the arriving list of the arithmetic
passage to the outgoing list at $\theta_{i+1}$ or, if
$i+1=k_*$, the last compact request at the last sites,
preserving energy, worst mean length and the upper bound
on deficit with sampling.
\end{lemma}
\begin{proof}
Use \eqref{group} with $m=2J_0+21-r$.
Let $\mathcal P=\{\alpha j:0\le j\le4R\}$ and include infinity.
Use the same circles as above, and the last sites of Gu,
Proposition 3.1 at the last step. Their spacing and distance
from all poles have polynomial logarithmic bounds in $L$.
In particular the final radius has logarithm
$-A_f+O(\log p_f)$ with Gu's final scale and prime. Distinct
finite poles have distance at least $|\alpha|$.

Use Gu's Section 6.1 with $X_c=W-W^{3/4}$ and
$c_*=\exp(-T e^{-W^{3/4}/2})$. Multiply old data by $c_*$,
predict, and take the shifted preimage with scalar
$c_*b_{\rm rel}^{m(J_0+1)}$ at the new sites as in
\cite[Section 10]{Ord}. In detail, write $\iota$ for shifted inclusion at reduced
width and $\widehat X$ for prediction from $c_*X$. Put
$B_*=b_{\rm rel}^{m(J_0+1)}$. For the new request $S'$ the cost
against $(c_*B_*\iota)^{-1}\widehat X$ equals the cost of
$c_*B_*\iota S'$ against $\widehat X$ by the quotient identity.
The reserve $B_*$ and its reciprocal have
polynomial log size in $W$. They are inverse automorphisms
on this complex run. The damping kernel thus costs at most
$100\operatorname{rank}(\mathcal E)\lambda_{i+1}
 e^{-W^{3/4}/2}G_{\rm mass}/b=L^{-\infty}$ in length units.
Here $\mathcal E$ is the ambient connection at the old
range, of rank polynomial in $W$. The inclusions preserve
the last coordinate and embed regular
blocks. Prediction, preimage and reset use the datum once,
giving the same energy estimate and reducing the problem to
the new request at fraction $\rho$ in the old width.

Use the steps of Gu, Section 6.2, with radius
$\operatorname{dist}(x,\mathcal P)/200$, chart twice that,
inner entry at $|x|\le H_0=10(1+|\alpha|)R$, and exterior
reentry at $\log|x|\ge W/2$. Use the same merger priority,
outer barrier $B_c=W(\log W)^{1/5}$, small radii $e^{-L^4}$,
and limits $J_0$ exterior steps and $J_1=\lceil L^{12}\rceil$
total steps. The old circle potential in Gu's Lemma 6.2
is unchanged, since its product formula uses only the old
centers and $\lambda_{i+1} n_i/r_{\rm mesh}=1/2+o(1)$.
For each pole the positive barrier $B_c+1-\log|x-a|$
starts at most $O_\alpha(B_c+A_f+\log p_f+1)$.
For the nearest pole the full-step log variance is at least
$1/(2\cdot200^2)$ by the first Fourier mode of the logarithm on the step circle. On exterior
steps the ratio of step radius to $|x|$ is at least $0.6/200$.
Couple an interrupted step to its full exit, losing at most
one in total expected variance at termination. Sum log
squares over the poles and use $(\log^+|x|)^2$ separately
for the exterior count, as in that lemma. The failure
probability is therefore bounded up to fixed factors by
\[
 \frac1{B_c-A'}+\frac{(4R+1)(B_c+A_f+\log p_f+1)}{L^4}
 +\frac{(4R+1)(L^4+B_c+1)^2}{J_1}
 +\frac{1+B_c^2}{J_0}=o(\rho).
\]

Indeed $\log R=O(\log W)$, $W^c=L^{o(1)}$ for each fixed
$c$, and the last term is $O((\log W)^{-1/5})$.
The old centers are unchanged even if an old site lies
on the ray of starts, since the potential is independent
of the column determinations.

In an inner part use the entire compact list at one common
fraction. There is no Green function charge. To check the
bounds there, use half-planes in the coordinate $x/\alpha$.
Start to the right of the integer starts at distance comparable
to $R$. The simplex bound and the integral along the ray
give log size polynomial in $W$ there, even for negative
$\Re\alpha$. Within a fixed multiple of $R$, the vertical
and horizontal paths of Gu, Section 2.3 in the dilated
coordinate cost $O_\alpha(1+L^4+\log R)$ per simple pole
in the integrated norm and $O_\alpha(R)$ for the constant
part. Outside, continue radially from the starting circle.
Variation of constants gives log size at most
$|x|+\operatorname{poly}_\alpha(L)$, with the same estimate
on the charts using their maximum radius. On the left
half-plane in the original $x$ coordinate the radial
exponential is bounded by one. The rotated cut and the
negative real seam have different roles. A disk missing the
poles meets at most one gap on the rotated line. Its two
compact bases differ by a rational triangular matrix and
inverse by Section 2. Thus the entire inner request is
unchanged in action at a common fraction after continuation.

Use the sectorial prescription and bumps of Gu, Lemma 6.3,
on the original logarithm $q=\log x$, restarting with
$|\Im q|\le\pi$ at each exterior entry. Chart log changes
are below $0.011$, so all turn indices are in the chosen
interval by the $J_0$ bound and the $W/2$ restart at
each outward crossing. More precisely within an exterior
part $\log x$ is continued, so the number of turns in
absolute value is at most $1+0.011J_0/(2\pi)$.
Use compact columns for $\Re q\le X_c$ and sectorial
ones to its right. For a bad turn $k$ the bump is
\[
 \omega_k(q)=\chi(a)\min\{2,8\log(1/a)/\log W\},
 \qquad a=4|q-X_c-k\beta|/W ,
\]
extended by $2$ at the center. Take a fixed smooth cutoff
between zero and one equal to one through $1/2$ and zero
from one onwards. The capped logarithm is superharmonic
near the center. On the cutoff annulus the positive part
of the Laplacian is $O(1/(W^2\log W))$, also in the
rescaled step disk by the logarithmic derivative bound.
The stopped mean excess is at most $\epsilon_0$ below
by comparison with a quadratic on that disk. Compact charts cost at most
$e^{X_c+0.011}+\operatorname{poly}_\alpha(L)$ in log size
before damping, including reserve and grouped coefficients.
On sectorial charts Section 4 applies. In the band
$|\Re q-X_c|\le2W^{3/4}$ the bump for each chart sector
exceeds one, so any active term has zero exponential
coefficient there. Farther right a seam change costs a
multiple of $c_* e^x$ of depth at least
\[
 \lambda_{i+1}\big(\tfrac12 e^{W+W^{3/4}-0.011}
                    -\operatorname{poly}_\alpha(L)\big)>500T .
\]
This uses $W^{3/4}/\log L\to\infty$ and does not depend
on the angle of the finite poles.

The compact and sectorial formulas may be exchanged
on an active term in the band because its entire grouped
column, evaluated on that turn, has zero exponential
coefficient. A point can move by less than $0.011$ in $q$,
so this argument also covers departure on one side of
the switching line and arrival on the other. On a seam
both adjacent indices have the bump bound in the band.
At any exterior entry $|\Re q-X_c|>W/4$ (at an outgoing
site or just above $W/2$), and the same separation holds
at inner entry and at merger.

At a node use common fraction equal to conditional failure
probability plus $jr\epsilon_0$, where $j$ exterior steps
remain and $\epsilon_0=C_0/(W^2\log W)$ is Gu's bump error.
Add the exceptional bumps on exterior terms only, capping
at one. Initially this costs $o(\rho)$ and at failure all
requests vanish. An inner step uses the common conditional
mean. On an exterior step the loss of one unit of $j$ pays
for at most $r$ bump errors. Concavity preserves the
supermean bound. Use zero for inactive departure columns and
restore at arrival. Indeed replacing a column by zero at a departure
fraction one leaves its request unchanged and the zero
column can be used throughout that edge. Restoring it at
arrival can only increase the cost on the right. Initially
$J_0r\epsilon_0=O_r((\log W)^{-2/5})=o(\rho)$.
At changes between inner and exterior parts the bumps vanish. At exterior
entry spend one reserve factor by the grouped identity,
at inner entry expand terms in the enlarged full list.
After $s$ such spends the factor common to all columns
is $c_* b_{\rm rel}^{m(J_0+1-s)}$. The grouped terms
are whole columns with coefficient one before inner
reexpansion. At reexpansion powers of $\beta$ are actual
labels. No inverse scalar acts on $Q_h$ or is passed
through arithmetic transfer.
Both changes of list use only rational combinations between actual columns.
A branch adjustment at either switch is a full turn since
the entry from outside still has modulus at least
$0.995H_0$. The last compact request starts
inside, where its single column is contained in the full
list at the same common fraction. After $s$ exterior parts at most
$2s+1$ range increases have occurred. The remaining
$2(J_0+1-s)+7$ or more absorb all unused scalar powers,
as each costs $O(m)=o(D_c)$ degrees per part.

Apply II, Proposition 7.13 once per full list, preserving
conditional failure and bump means and terminal merger
indices by exact sampling as in Gu, Section 6.4. Pad stopped
histories and separate stationary inclusions from moving
edges. Only polynomially many levels and columns occur per
history. At merger the sectorial derivatives on matching
relative disks cost $\exp(\operatorname{poly}_\alpha(L))$
by Cauchy, negligible against the merger depth. Seam changes
act as zero by the previous estimate. Adjust turns and
expand the reserve into the old list at zero shift.
The conditional weights on old sites are allowed by worst
mean sampling. In particular keep the sampling independent
of the pad index. At any fixed finite instance use the
conditional barycentre of the finitely many quantities just
listed, including the indicators for every merger index,
and retain a finite support giving this same vector.
This samples a whole list together. A separate choice for
each column would give no such deficit bound. Telescoping on common buffers now proves the
deficit inequality, including the last compact comparison.
\end{proof}

\section{Iteration and conclusion}
\begin{proof}[Proof of Theorem~\ref{move}]
Assume the dependence of Section~\ref{rules}. Initialize
at width $T$ by the sectorial request itself. With $b_{\rm col}$
columns its normalized length is at most
$D_{\rm init}=b_{\rm col} b_0/b=L^{o(1)}$, and the
initial energy is at most $400D_{\rm init}$ as in
\cite[Section 7]{Gu} and II, Lemma 7.6. For the latter
use mesh depth $r_{\rm mesh}/2$, denominator of zero energy,
clip to $[0,100T]$, and use $n_0/r_{\rm mesh}=1+o(1)$
in the patching bound $200(n_0/r_{\rm mesh})D_{\rm init}$. The number of
columns and the system ranks are polynomial in $W$.
Prepare the auxiliary graphs for all rounds together.
Only the moving datum is used once per passage, so
the persistence and error bounds in Gu's iteration apply
through $2k_*=O(\log L)$ passages. Negligible errors
remain negligible and the sampled deficit starts at zero.
Alternating the two lemmas yields the last compact request
at width $T(1-\rho)^{2k_*}=TL^{-o(1)}$ with energy and
worst mean length below $L^2$ and negligible sampled
deficit. The general fixed field affects the terminal
length ratio only by a fixed factor. The finite argument
in II, Section 11 will be applied only to $e^x$.

Take the preimage on the constant regular coordinate and last
row. This gives $\beta^N(1,e^{x-2R\alpha}-1)$. Apply the
horizontal map $(y_0,v_0)\mapsto e^{2R\alpha}\beta^{-N}(y_0+v_0)$
on this complex run. It and the inclusion have wide constant
coefficients. The subconnection has
$y_0'=0$, $v_0'=v_0+y_0$, which verifies horizontality
directly. The first map is injective, so taking the preimage
does not increase length. Both operations are free and use
the datum once. The resulting $e^x$ contradicts
\cite[Proposition 3.1]{Gu} and II, Section 11. This proves relative
transcendence. Adjoining a transcendental element to an
independent pair gives the second assertion.
\end{proof}

\paragraph{Scope.} The argument gives no joint assertion
at distinct arguments and does not establish independence
of $e,\gamma$ and the Euler--Gompertz constant over
the field of ordinary periods.

\paragraph{Disclosure.} This paper was developed and written
primarily by OpenAI's ChatGPT under the author's direction.
No part has been checked and understood by a human.
The author takes responsibility for the submission.

\end{document}